\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[hmargin=1.12in,vmargin=1.03in,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{teal}{HTML}{075E61}
\usepackage[colorlinks,linkcolor=teal,citecolor=teal,urlcolor=teal]{hyperref}
\hypersetup{pdftitle={Balanced returns in the Kolakoski sequence at the fourth generation},
 pdfauthor={Johnny Paglino}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{conjecture}{Conjecture}

\newtheorem{question}[theorem]{Question}
\newcommand{\card}{\#}
\newcommand{\ol}[1]{\overline{#1}}
\newcommand{\al}{\{1,2\}}
\newcommand{\ran}{\operatorname{range}}
\newcommand{\tail}{\operatorname{tail}}
\newcommand{\col}[1]{\texttt{#1}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\title[Balanced returns at the fourth generation]{Balanced returns in the Kolakoski sequence\\ at the fourth generation}
\author{Johnny Paglino}
\thanks{Independent. ORCID \href{https://orcid.org/0009-0004-6768-9612}{0009-0004-6768-9612}.}
\date{December 2026}
\begin{document}
\raggedbottom
\begin{abstract}
At a cut in the Kolakoski sequence $K$, compare the first balanced
return with the distance to the expanded end of the first balanced
block at an ancestor. Earlier work gives sharp bounds
$4,10,82$ for the smaller of the two at separations one, two and three.
We conjecture that at separation four there is no bound in $K$
(Conjecture B) and, more weakly, none over all sequences whose run
lengths can be taken again and again within $\{1,2\}$ (Conjecture A).
We verify the value $204\,741\,077$ in $K$, and a value above
$11\,734\,008\,313\,649$ in another such sequence, which supports
Conjecture A only. A computer-assisted theorem shows that every value
above 54 has the same offset and, up to exchange of letters, the same
first three colours. Conjecture A holds exactly when a finite test
succeeds at every depth. For four cuts spaced four generations apart,
the smallest of the four waits is at most 254, and at most 894 when
all are measured from the lowest cut. Both bounds are sharp. Over
$\{1,b\}$ the sharp two-generation bound is $b^3+b^2+b$ for even
$b\ge4$, and for odd $b\ge3$ both distances can be infinite.
\end{abstract}
\maketitle

\section{The question}

The Kolakoski sequence $K=1221121221221121\ldots$ begins with 1
and gives the lengths of its own runs. A run is a maximal constant
block. The cut $p$ comes after $p$ letters, so cut zero precedes the word.
Write
\[
 H(n)=\sum_{i=1}^n(2K_i-3),\qquad
 P(n)=\sum_{i=1}^n K_i=\frac{3n+H(n)}2.
\]
The first positive return to the present height is
\[
 d(p)=\min\{m>0:H(p+m)=H(p)\},\qquad \min\varnothing=\infty.
\]
It is the length of the shortest nonempty balanced block starting at
the cut. A block is \emph{balanced} if its two letters have equal counts.

The parent of $p$ is the cut just before the letter representing the
run that contains site $p+1$. Iterating gives the $k$th ancestor $q$,
characterized by
\[
             P^k(q)\le p<P^k(q+1).
\]
Superscripts on maps denote iteration. Expand the shortest balanced
block at $q$ through the $k$ generations. Its left end need not coincide
with $p$. Measure the distance from $p$ to its right end and put
\begin{equation}\label{eq:score}
 e_k(p)=P^k(q+d(q))-p,\qquad
 B_k(K)=\sup_{p\ge0}\min\{d(p),e_k(p)\}.
\end{equation}
Set $e_k(p)=\infty$ when $d(q)=\infty$.
The sharp bounds in \cite[Theorem 1]{three} are
\begin{equation}\label{eq:three}
          B_1(K)=4,\qquad B_2(K)=10,\qquad B_3(K)=82.
\end{equation}

Here are two versions of the question left open in \cite[\S4]{three}.
In both we use the score $\min\{d(p),e_4(p)\}$. A \emph{row} is a
sequence over $\al$, infinite to the right or in both directions. It
is \emph{smooth} if its run lengths, their run lengths, and so on, all
lie in $\al$. Cuts, ancestors, $d$ and $e_k$ are defined in it as in
$K$, with run boundaries in place of the values of $P$.
Section~\ref{sec:images} gives the conventions.

\begin{conjecture}\label{con:all}
The scores at separation four are unbounded over all cuts in all
smooth rows over $\al$.
\end{conjecture}
\begin{conjecture}\label{con:four}
$B_4(K)=\infty$.
\end{conjecture}
Conjecture~\ref{con:four} implies Conjecture~\ref{con:all}. In either
class the assertion is equivalent to the following. Given any $M$
there is a cut in that class whose own wait and whose
fourth ancestor's wait both exceed $M$. Indeed
$d(q)\le e_4(p)\le 16d(q)$ since every letter produces between one
and sixteen letters and the first image contributes at least one.
The factor 16 can be replaced by 9 below. No single cut has to work
for all $M$.

For example, cut 7 follows $1221121$. Its second ancestor is cut 3.
The ten letters $2212211211$ following cut 7 first balance at their
end. At cut 3 the first balanced block is $112122$, whose image
under two expansions ends at cut 21. Thus $d(7)=10$ and $e_2(7)=14$.

\subsection{Results and limits}
At $p=849\,250\,755$ in $K$ the two distances in
\eqref{eq:score} are $951\,001\,112$ and $204\,741\,077$.
The earlier search \cite[\S4]{three} gave a lower bound of
$76\,262$. The score above $11\,734\,008\,313\,649$ in a smooth
row (Section~\ref{sec:adaptive}) supports Conjecture~\ref{con:all}
only. Section~\ref{sec:test} characterizes that conjecture by
a finite test at every depth. A cut can start inside a run, and
the test keeps this information at each level.

Section~\ref{sec:four} reduces Conjecture~\ref{con:all} to two prefix inequalities and
Conjecture~\ref{con:four} to those inequalities with an occurrence condition. Section~\ref{sec:chain} shows how the same alignment
limits repeated long waits on a chain. In particular, the waits at levels
$0,4,8,12$ cannot all exceed 254. Section~\ref{sec:depth}
proves that long waits do recur down the expansion of a single letter
when the separation is allowed to depend on the threshold. The bound
on that separation is exponential in the threshold.

The general alphabet result in Section~\ref{sec:two} has a short proof
by hand. It identifies every equality case for even $b\ge4$ and explains
the value $584$ at $b=8$ found by finite computation in
\cite[Proposition 5]{three}. Theorems~\ref{th:alignment} and \ref{th:chain}
are computer-assisted. Proposition~\ref{prop:marker}, its smooth
version, the depth criterion, Corollary~\ref{cor:thirteen} and the remark
after Corollary~\ref{cor:progression} use these theorems and are
computer-assisted in the same sense. The bounds 54 and 894 use small
exhaustive computations. The upper bound 254 follows from the alignment, hence
from the first of these computations, and from a single expansion
of a two-letter seed through twelve rows. The claims that 254 and 894
are reached in $K$ are also computer-assisted, as are all the large
examples of Section~\ref{sec:checks}.

\subsection{Background}
Oldenburger \cite{old} studied the sequence before Kolakoski
posed his problem \cite{kol}. Smooth words and
the distinction between the full language and the factors of $K$
are discussed in \cite{dek,ch}. Mitchell, Walton and Whittaker
\cite[Corollary C]{mww} obtain balanced smooth words of every even
length. Kilpatrick \cite[Lemmas 3.1--3.2]{kil} classifies the
minimal returns to even multiplicities. Zwierzy\'nski
\cite[Proposition 4.1 and Theorem 6.6]{zwi} bounds gaps between
even-count prefixes in $K$ by 8 and the wait for a shuffle-square
prefix at any cut of a smooth row by 24. The block $11$ has
even counts but unequal counts, and $12$ has equal counts but odd
counts. Here we require equality at two related starting points.
Della Corte \cite[Definitions 4--5]{dc} tracks the phase of iterated
expansions of a located word. Hammam \cite[Sections 3--4]{ha18}
studies discrepancy at successive prefix boundaries.
In the sources checked we did not find the restriction above 54,
the two sharp four-cut bounds or the general formula for even
$b\ge4$.
The unbounded discrepancy theorem \cite{range} and the local
discrepancy theorem of Liu and Liu \cite{liu} supply many individual
excursions. Aligning two of them at a prescribed depth is a further
problem. Following \cite{range} and \cite[Lemma 8.2]{affine},
we apply the counting argument to intervals
whose left and right endpoints both move under expansion.

\subsection{Rows and images}\label{sec:images}
A row over $\{1,b\}$, $b\ge2$, is infinite to the right or in both
directions. Write $\Delta$ for the run-length map. A row is
\emph{smooth} if all iterates of $\Delta$ are defined over the same
alphabet. In a row with a first letter we count its full initial run.
Write $K_b$ for the fixed point starting with 1, so $K_2=K$.
The notation $d$ and $e_k$ also applies to smooth rows, using the
successive run boundaries in place of the iterates of $P$ and counting
letters with weights $-1,+1$ regardless of $b$.

For a finite or one-sided word $w=w_1w_2\cdots$ define
\[
 E_c(w)=c^{w_1}\bar c^{w_2}c^{w_3}\cdots,\qquad \bar c=b+1-c .
\]
For a string of phases $\alpha=c_1\cdots c_k$ write
$F_\alpha=E_{c_k}\circ\cdots\circ E_{c_1}$. The phases are listed
from the ancestor down. The image of the first letter, called the
first tile, has length $|F_\alpha(w_1)|$. A descendant cut has offset
$j$ in this tile, with $0\le j<|F_\alpha(w_1)|$. For $K$ the phase at
the first expansion from cut $q$ is $1+(q\bmod 2)$, and the next
phases are given by the parities of $P(q),P^2(q),\ldots$.

\section{The fourth generation}\label{sec:four}

\begin{theorem}[Forced alignment, computer-assisted]\label{th:alignment}
Let $p$ be any cut of a smooth row over $\al$. Let $t$ be the word
to the right of its fourth ancestor $q$, and let $\alpha=c_1c_2c_3c_4$
and $j$ be the phases and offset. If
\[
                  \min\{d(p),e_4(p)\}>54,
\]
then
\begin{equation}\label{eq:phase}
       t_1=2,\qquad c_1c_2c_3=111,\qquad j=3 .
\end{equation}
The constant 54 is sharp. In $K$ the three cuts $q,P(q),P^2(q)$
are therefore even and $p=P^4(q)+3$.
\end{theorem}

\begin{proof}
A finite factor of a smooth row passes the following test. Reject
any run longer than 2. Take the list of run lengths and delete the
first and last entries if they are 1, acting on each end separately.
A single entry of 1 is deleted just once. Repeat until empty.
The retained runs are complete, so each new word is a factor of the
next row. This proves necessity, which is all the computation uses.

Let $w$ be a finite prefix of $t$. For any finite word $u$ put
$\tau(u)$ equal to the length of its first nonempty balanced prefix,
or $\infty$ if none is seen. Denote removal of the first $j$ letters by
$\tail_j$. For each $\alpha$ and allowable $j$ form
\begin{align}
 v&=\tail_j F_\alpha(w),\nonumber\\
 n&=\min\big\{\tau(v),\, |F_\alpha(w[1:\tau(w)])|-j\big\}.
 \label{eq:update}
\end{align}
Here $w[1:r]$ is the prefix of length $r$. The second entry is
$\infty$ for $\tau(w)=\infty$. A finite minimum is exact in every
continuation. Any unseen endpoint lies strictly beyond $v$.

Partition the top words by their prefixes $12,21,1121,1122,
2211,2212$. These cover all possibilities since triples are forbidden.
For each prefix and first three phases, Table~\ref{tab:cert} gives
the maximum of $n$ over the offsets. Changing $c_4$ only exchanges
the bottom letters. An asterisk denotes $\infty$ in the finite
calculation. Whenever the maximum exceeds 11, its subscript is the
\emph{only} offset giving more than 11. For example, for $1121$ and
phases $2211$ the image is $12112212211212212211$, the first tile
has length 6, and the six answers are $2,2,4,2,*,2$.
The possible tile lengths, obtained from the two single letters,
are $1,2,3,4,5,6,9$.

\begin{table}[ht]
\centering
\caption{Maximum known pair distance by top prefix.
Subscripts identify the twelve cases to continue.}
\label{tab:cert}
\begin{tabular*}{0.87\linewidth}{@{\extracolsep{\fill}}crrrrrr@{}}
\toprule
$c_1c_2c_3$ & $12$ & $21$ & $1121$ & $1122$ & $2211$ & $2212$\\
\midrule
111 & 2 & 5 & 2 & 2 & $18_3$ & $*_3$\\
112 & 6 & 6 & 6 & 6 & 6 & 6\\
121 & 2 & 6 & 2 & 2 & 6 & 6\\
122 & 11 & 9 & $*_2$ & $18_2$ & $19_2$ & $*_2$\\
211 & 6 & 6 & 6 & 6 & 10 & 10\\
212 & 8 & 11 & 10 & 10 & $18_0$ & $18_0$\\
221 & 7 & 7 & $*_4$ & $17_4$ & $16_4$ & $18_4$\\
222 & 6 & 7 & 6 & 6 & 10 & 10\\
\bottomrule
\end{tabular*}
\end{table}

For the stars outside \eqref{eq:phase}, append one letter at a time,
discarding words that fail the run test. Stop as soon as $n$ is
finite. The resulting prefixes, along with the other subscripted
cases, are listed in Table~\ref{tab:continue}. To check completeness
by hand, the only discarded extensions besides triples are
\[
 11211211,\quad 112112121,\quad 112112211,\quad 11211221212,
\quad 112121,\quad 221212 .
\]
Their retained run lengths are respectively $21212,212111,21222,
2122111,2111,2111$. The first gives $111$ at the next test and the
others already contain a triple. Column $n_1$ shows that outside
\eqref{eq:phase} the maximum is 54.

For sharpness take $q=243$, $p=1\,237$ in $K$. The first tile spans
cuts $[1\,233,1\,239)$, the phases are $2212$, and
$d(q)=66$, $d(p)=54$, $e_4(p)=329$. The verification of these
integers and independent checks of the bounds are described in
Section~\ref{sec:checks}.
\end{proof}

\begin{table}[ht]
\centering
\caption{All surviving prefixes. The first distance $n_1$ is
\eqref{eq:update}. The other columns are obtained by two successive
applications of \eqref{eq:chainupdate} in Section~\ref{sec:chain}.}
\label{tab:continue}
\begin{tabular*}{0.75\linewidth}{@{\extracolsep{\fill}}cc l rrr@{}}
\toprule
$c_1c_2c_3$ & $j$ & $w$ & $n_1$ & $n_2$ & $n_3$\\
\midrule
111 & 3 & 2211 & 18 & 89 & 254\\
    &   & 2212 & $*$ & $*$ & 254\\
\midrule
122 & 2 & 112112,\;11212,\;1122 & 18 & 64 & 254\\
    &   & 2211 & 19 & 93 & 467\\
    &   & 221211,\;22122 & 28 & 142 & 718\\
\midrule
212 & 0 & 2211,\;2212 & 18 & 88 & 447\\
\midrule
221 & 4 & 11211212211,\;11211212212 & 46 & 178 & 894\\
    &   & 112112212112 & 54 & 178 & 894\\
    &   & 1121122122 & 47 & 178 & 894\\
    &   & 112122 & 28 & 142 & 718\\
    &   & 1122 & 17 & 86 & 432\\
    &   & 2211 & 16 & 64 & 254\\
    &   & 2212 & 18 & 64 & 254\\
\bottomrule
\end{tabular*}
\end{table}

For a word $u$ over $\al$ write $h(u)=\card_2(u)-\card_1(u)$, and
let $\ol u$ exchange its letters. Let $X^+(K)$ consist of one-sided
words every finite prefix of which occurs in $K$. This definition
keeps the starting point free, including the origin.

\begin{proposition}[A single marked word]\label{prop:marker}
Conjecture~\ref{con:four} holds if and only if there is an infinite
word $t$ over $\al$ such that, with $v=E_1^4(t)$,
\begin{align}
 h(t[1:r])&>0 &&(r\ge1),\label{eq:positive}\\
 h(v[1:r])&\le0 &&(r\ge4),\label{eq:negative}\\
 1122v&\in X^+(K)\quad\text{or}\quad
             \ol{1122v}\in X^+(K).\label{eq:marker}
\end{align}
\end{proposition}
\begin{proof}
Take pairs with both waits tending to infinity, passing to a subsequence
on which the top suffixes converge prefix by prefix and $c_4$ is constant.
Such a subsequence exists by diagonal selection over a finite alphabet.
Expansions preserve prefixes.
By Theorem~\ref{th:alignment} each sufficiently late top suffix begins
with 2, hence with 22 since a second letter 1 would balance it. It is
preceded by 1 since $K$ starts with 1 and has no triple. A unit-step
walk starting upwards stays positive until its first return. This gives
\eqref{eq:positive}.

Exchange the bottom letters if necessary to make $c_4=1$. Now
$E_1^4(2)=12211$ and the cut comes after $122$, at height 1.
The first step from there is down. Avoidance of height 1 therefore gives
\eqref{eq:negative}. The preceding top letter 1 produces successively
$2$, $22$, $1122$ and $121122$ immediately to the left of the four
images. Indeed runs alternate and the first run of the image on
the right always has letter 1. This gives \eqref{eq:marker}.

Conversely, work with arbitrarily long occurrences from
\eqref{eq:marker}, exchanging the bottom letters in the description
if needed. The word $t$ starts with 22 by \eqref{eq:positive}.
The marker $1122$ consists of two complete runs immediately before
$v$. Thus the next row has $22$ just before $E_1^3(t)$. This is a
complete run, so the following row has a 2 before $E_1^2(t)$.
The latter begins with 1. Its complete runs give $E_1(t)$, beginning
with $11$, necessarily a complete run even without a left marker.
We recover $t$ in the fourth row. For any fixed number of recovered
letters take a sufficiently long prefix to include the end of each
required run and the next letter at each step. The derivative of $K$
is $K$, so the cut after the first three letters of $v$ has the specified
fourth ancestor in $K$. Equations \eqref{eq:positive} and
\eqref{eq:negative} give arbitrarily long waits at the two cuts.
\end{proof}

\subsection{Which starting points are allowed?}\label{sec:admissible}
Call a right-infinite word a \emph{smooth ray} if each of its finite
prefixes is a factor of some smooth row. The row may depend on the
prefix. A ray can start inside a run at a higher level. Thus its
successive run-length words, if computed by treating every initial
run as complete, need not all be smooth.

\medskip\noindent
\textbf{Smooth version of Proposition~\ref{prop:marker}.}
\emph{Conjecture~\ref{con:all} holds if and only if a smooth ray $t$
satisfies \eqref{eq:positive} and \eqref{eq:negative}. If every
finite smooth factor occurs in $K$, the two conjectures are equivalent.}

\begin{proof}
Take scores tending to infinity among smooth rows. As in
Proposition~\ref{prop:marker}, Theorem~\ref{th:alignment} gives the
phases and the offset. The fourth ancestors' waits tend to infinity
since $e_4(p)\le9d(q)$. A diagonal limit of their right-hand words
is a smooth ray and satisfies both inequalities. No preceding
letter is needed in this direction.

Conversely, take an occurrence of $t[1:N]$ in a smooth row.
Expand the entire row four times, choosing at each stage the colour
1 for the first run over this occurrence. This is possible since
we can alternate in both directions from the specified run, up to
the left end if there is one. Each expansion gives a smooth row
whose run lengths recover the preceding row. The chosen occurrence
now gives a prefix of $v$ of length at least $N$. Put the bottom cut
three letters inside the first tile, which is $12211$. The top wait
exceeds $N$ by \eqref{eq:positive}, and the bottom wait exceeds
$N-3$ by \eqref{eq:negative} since the height at the cut is 1.
The image of the top endpoint also lies beyond the observed word.
This proves Conjecture~\ref{con:all}.

The full-language conjecture, in the form used here, says that every
finite factor of a smooth row occurs in $K$. This is the
full-language formulation associated with Dekking
\cite[Proposition 2]{de81} and Kimberling's interchange question
\cite{kim}. Dekking uses the fixed point beginning with 2, which is
$K$ without its first letter. Full language for that word suffices.
For clarity, closure of its language under letter exchange also
suffices. Write $y=\Delta y=221\cdots$ for that fixed point.
Each prefix $w$ of $y$ has its exchange somewhere strictly later.
Take a longer prefix $W$ containing that copy. A later occurrence
of the exchange of $W$ contains $w$, so every prefix occurs
arbitrarily far to the right by iteration. Now induct on the
length of a word passing the run test. If its trimmed derivative
is empty, it is a letter or an unequal pair and occurs in $y$.
Otherwise take an interior occurrence of its trimmed derivative
in $y$. The corresponding complete runs in $y$ and one letter
of each adjacent run where a singleton was discarded give the
desired word or its exchange. Closure supplies both. Thus $y$,
and hence $K$, contains every smooth factor. Under that hypothesis,
we can take the top occurrence in $K$. Since the ray starts with
$22$, it has a preceding 1 there. The four expansions just used
therefore give $1122E_1^4(t[1:N])$ as a smooth factor, by the
left-marker calculation in Proposition~\ref{prop:marker}. By the
same hypothesis this factor occurs in $K$ for every $N$, proving
\eqref{eq:marker} and hence Conjecture~\ref{con:four}.
\end{proof}

\section{Four cuts spaced four generations apart}\label{sec:chain}

Consider cuts $p_0,p_1,p_2,p_3$ in successive rows four generations
apart, listed from top to bottom. Thus $p_i$ is the fourth ancestor
of $p_{i+1}$. There are two natural ways of comparing their waits.
With the convention $e_0(p)=d(p)$ put
\[
      U=\min_{0\le i\le3}d(p_i),\qquad
      V=\min_{0\le i\le3} e_{4i}(p_3).
\]
The first compares four lengths in their own rows. The second measures
every endpoint from the same cut in the bottom row.

\begin{theorem}[Computer-assisted]\label{th:chain}
In every smooth row over $\al$ one has $U\le254$ and $V\le894$.
Both constants are sharp in $K$. In fact, if all four individual
waits exceed 54, then $d(p_3)=254$.
\end{theorem}

\begin{proof}
Write $T(w)=\tail_3 F_{1112}(w)$ for words beginning with 2. A step
satisfying \eqref{eq:phase} produces either $T(w)$ or its exchange.
Since $F_{1112}(2)=21122$, the former starts with 22 and the latter
with 11. In particular these are maps on prefixes with a fixed deletion
at the left.

Suppose $U>54$. For each step $e_4(p_{i+1})\ge d(p_i)$, so all three
steps satisfy \eqref{eq:phase}. The next step requires the letter 2
at its start. Thus the first two steps use $T$ and only the last
allows an exchange. The top word begins with 22. Consequently the
bottom word begins with $T^3(22)$ or its exchange. For clarity, the
entire calculation needed here is
\[
\begin{array}{c|r|l|r}
i& |T^i(22)|&\text{initial letters}&\text{first return seen}\\ \hline
1&11&22122121122&\text{none}\\
2&57&2212212112212211\ldots&\text{none}\\
3&284&2212212112212211\ldots&254 .
\end{array}
\]
One can check the last entry by starting with $22$ and repeating
three times the four expansions $1,1,1,2$ followed by deletion of
the first three letters. The sums on the first 253 nonempty prefixes
are positive and the sum at 254 is zero. This proves the claim for $U$.

For the second bound suppose $V>894$. The last step satisfies
\eqref{eq:phase}, since both endpoints at that step exceed 894.
The preceding step must also satisfy it. Otherwise an endpoint at
distance at most 54 in the row of $p_2$ maps to distance at most
$9\cdot54$ in the last row. Indeed each letter has image length
at most 9 and the offset is subtracted. Thus from $p_1$ downwards
the maps are $T$ and then $T$ up to a final exchange.

It remains to allow an arbitrary first step. If $n\le11$ in
\eqref{eq:update}, its endpoint could cost at most $11\cdot9^2=891$
below. Thus we need only the subscripted cases in Table~\ref{tab:cert}.
For each of the eighteen prefixes in Table~\ref{tab:continue} choose
$c_4$ so that $v_1=2$, as required for the next step. Starting with
$(v,n)$ from \eqref{eq:update}, apply the update
\begin{equation}\label{eq:chainupdate}
 (v,n)\ \longmapsto\ \left(T(v),\,\min\{\tau(T(v)),\,|T(v[1:n])|\}\right)
\end{equation}
twice, with the usual convention when $n=\infty$. An expansion
preserves order of endpoints, so it suffices to keep the earliest.
An endpoint beyond the available prefix stays beyond its image.
A final exchange changes neither the length nor the time to balance.
The last two columns of Table~\ref{tab:continue} give the resulting
distances after each step. All the final distances are finite and
none exceeds 894, a contradiction.

The following chains certify sharpness. Each chain is listed from
the oldest cut to the youngest.
\[
\begin{array}{c|rrrr}
 &p_0&p_1&p_2&p_3\\ \hline
 \text{cut}&612\,944&3\,103\,116&15\,709\,292&79\,526\,577\\
 d&412&5\,780&21\,200&254\\ \hline
 \text{cut}&36\,499&184\,876&935\,884&4\,738\,009\\
 d&28&54&178&1\,172\\
 \text{distance in bottom row}&3\,572&1\,376&894&1\,172
\end{array}
\]
\end{proof}

\begin{corollary}\label{cor:thirteen}
On any chain of ancestors in a smooth row over $\al$, at most three
of any thirteen consecutive cuts have wait greater than 254.
\end{corollary}
\begin{proof}
By \cite[Corollary 2]{three}, which holds in every smooth row,
two cuts on one chain with waits greater than 82
must be at least four levels apart. Four of them in thirteen levels
would have all three gaps equal to four, contrary to
Theorem~\ref{th:chain}.
\end{proof}

\begin{question}
Can the three waits at levels $0,4,8$ be simultaneously arbitrarily
large in $K$? A positive answer implies Conjecture~\ref{con:four}.
Theorem~\ref{th:chain} rules out extending this question to four waits.
\end{question}

\section{What can be proved if the depth may vary}\label{sec:depth}

For a cut $q$ in $K$ define its descendant interval of cuts by
\[
             I_j(q)=[P^j(q),P^j(q+1))\cap\mathbb Z.
\]
Every cut in this interval has $j$th ancestor $q$. This is important
when comparing two excursions of the same walk.

\begin{theorem}\label{th:return}
For every integer $M\ge1$ there is $D(M)\le\exp(CM)$, with $C$
absolute, having the following property. For every odd cut $q$ of $K$ and every integer
$h\ge0$, there is a depth $j$ with
\[
             h<j\le h+D(M)
\]
such that $I_j(q)$ contains both an odd and an even cut with wait
greater than $M$.
\end{theorem}

In particular there is an infinite descending chain of cuts on which
the waits tend to infinity, with the gaps in generations chosen as
the argument proceeds. For each fixed threshold one can instead keep
all waits above that threshold and the gaps bounded. The ability to
choose the depth matters. By Theorem~\ref{th:alignment}, even an odd
cut with very long wait \emph{cannot} be the upper cut of a pair with
score greater than 54 at separation four.

We give the details since a prefix discrepancy bound alone gives no
control inside a prescribed descendant interval. Related estimates
for aligned towers appear in \cite[Theorem 4]{mean} for variances
and \cite[Theorem E]{affine} for the largest range over factors in a
row. The closest statement is \cite[Lemma 8.2]{affine}, the local
form of \cite{range} at an arbitrary cut. Since lengths do not
contract, it implies Lemma~\ref{lem:moving} with a larger lower
bound on $b-a$, and this would suffice for Theorem~\ref{th:return}.
We give a direct proof for intervals whose two endpoints both move.
In detail, the earlier window length is $L_0(B)=2^{4J_0+6}$ with
$J_0=\exp(O(B))$. If $b-a\ge L_0(B)$, the window at $P^j(a)$ is
contained in $[P^j(a),P^j(b)]$ for every $j$. An oscillation above
$B$ occurs in one of those windows for $0\le j\le 2J_0-2$.
A qualitative form with larger constants is contained in the proof of
\cite[\S3]{liu}.
For an interval of
cuts $[a,b]$ let $\ran[a,b]$ denote the maximum of $H$ minus its
minimum there. Intervals in the argument below contain integer cuts.

\begin{lemma}[Moving intervals]\label{lem:moving}
Let $B\ge1$ be an integer. There is $J=\exp(O(B))$ such that, for
all integers $0\le a<b$ with $b-a\ge 4\cdot2^J$, at least one of
\[
        [P^\ell(a),P^\ell(b)],\qquad 0\le\ell<2J,
\]
has range greater than $B$.
\end{lemma}

\begin{proof}
We localize the proof of \cite[Lemmas 6--8 and \S6]{range}.
Write $A_\ell=P^\ell(a)$, $Z_\ell=P^\ell(b)$,
$L_\ell=Z_\ell-A_\ell$. Suppose the ranges are all at most $B$.
For each row separately use the averages
\[
 F_\ell(s)=\frac{1}{L_\ell}
      \sum_{y=A_\ell}^{Z_\ell-1}
      \max_{\substack{A_\ell\le z\le Z_\ell\\ |z-y|\le s}} H(z).
\]
They are nondecreasing in $s$ with total increase at most $B$.
Clipping both ends is what permits a different reference height
in each row.
The number $J$ is fixed below and depends only on $B$. The estimate
holds for every $J$ for which the stated ranges are at most $B$.

\smallskip\noindent
\emph{A local estimate.}
For integral $m\ge\max(16,2B)$ set $I=32\ceil{\log_2 m}$, $T=2^I$.
Assume $I\le J$ and $0\le k<J$. We claim
\begin{equation}\label{eq:local}
 \sum_{j=0}^{I-1}\big(F_{k+j}(4T^2)-F_{k+j}(m)\big)\ge I/256.
\end{equation}
Partition $[A_k,Z_k)$ from the left into blocks of $T$ consecutive
starts, ignoring an incomplete final block. Reserve the last full
block as a margin. The retained starts $X$ number at least
$L_k-2T\ge L_k/2$. For a retained block $[c,c+T)$ and $x$ in it put
\[
 \Lambda_j=[P^j(c),P^j(c+T+3m)],\qquad
 \Omega_j(x)=[P^j(x),P^j(x+3m)],\qquad
 \delta_j(x)=\max_{\Lambda_j} H-\max_{\Omega_j(x)} H .
\]
Both intervals lie inside row $k+j$ since $3m<T$.
The counting estimate \cite[Lemma 7, (4.1)]{range} gives
\begin{equation}\label{eq:count}
               \sum_{x=c}^{c+T-1}\sum_{j<I}\delta_j(x)> TI/32 .
\end{equation}
For completeness, the word of length $3m$ at $x$, together with
the $I$ deficits, determines $x$ within the block. Two equal codes
would give equal words and equal starting heights on their respective
$\Omega_j$ by induction. Indeed equal words have equal maximal
prefix sums, and the deficits give equal absolute maxima. Equal
heights give equal parities, so the next expansions agree. By
$2P(n)=3n+H(n)$ the displacement is multiplied by $3/2$ at every
step. After $I$ steps it is integral, forcing the original displacement
to be divisible by $T$. There are at most $64(3m)^5\le m^9$
initial words by \cite[Lemma 5]{range}. The number of nonnegative
integer vectors of sum at most $I/16$ is at most
$16^{I/16}(16/15)^I<2^{3I/8}$ by the geometric series.
Since $m^9\le 2^{9I/32}$, fewer than $T/2$ starts have total deficit
at most $I/16$. This proves \eqref{eq:count}.

For $y$ in the half-open interval
$Y_j(x)=[P^j(x+m),P^j(x+2m))$, the window of radius $m$ lies in
$\Omega_j(x)$, and the clipped window of radius $4T^2$ contains
$\Lambda_j$. Indeed lengths do not contract and each expansion
at most doubles length. Thus the difference of the two local
maxima at $y$ is at least $\delta_j(x)$.

Write $r=3/2$. A subinterval of row $k$ of length $l$ has length
between $r^j(l-B)$ and $r^j(l+B)$ after $j$ steps, since the error at
each step in multiplication by $r$ is at most $B/2$. In particular
$|Y_j(x)|\ge r^jm/2$ and $L_{k+j}\le 2r^jL_k$. Each $y$ lies in
at most $m$ of the intervals $Y_j(x)$, by taking its unique
$j$th ancestor. With $\Delta_{k+j}=F_{k+j}(4T^2)-F_{k+j}(m)$ we get
\[
 \frac{r^jm}{2}\sum_{x\in X}\delta_j(x)
       \le m L_{k+j}\Delta_{k+j}\le 2mr^jL_k\Delta_{k+j}.
\]
Summing and applying \eqref{eq:count} over the retained blocks proves
\eqref{eq:local}.

\smallskip\noindent
\emph{Choice of scales.}
Take $s=1024B$, $m_0=16(B+1)$ and, for $0\le i<s$, set
\[
 I_i=32\ceil{\log_2 m_i},\qquad m_{i+1}=4\cdot2^{2I_i},
 \qquad J=I_{s-1}.
\]
Since $I_{i+1}=64I_i+64$ when both are defined,
$J=\exp(O(B))$. Apply \eqref{eq:local} at $m_i$ and sum over
$0\le k<J$. Each row occurs at most $I_i$ times. By nonnegativity,
\[
       \sum_{\ell<2J}(F_\ell(m_{i+1})-F_\ell(m_i))\ge J/256.
\]
Summing over $i$ telescopes. The left side is at most $2JB$ and
the right side is $4JB$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:return}]
If $q$ is odd the first image of the next letter consists of one
or two 2s. Its next image thus has length at least two. A block of
length two reaches length at least three within two more expansions,
since $11$ expands to $12$ or $21$. A block of length $l\ge3$
contains at least $(l-2)/3$ twos since $111$ is forbidden. Its new
length $l'$ therefore satisfies $l'-2\ge(4/3)(l-2)$.

Use Lemma~\ref{lem:moving} with $B=M+1$ and its value of $J$.
After $g=4+\ceil{\log_{4/3}(4\cdot 2^J)}$ steps the image length
is at least $4\cdot2^J$. Apply the lemma to the closed interval
with endpoints $P^{h+g}(q),P^{h+g}(q+1)$. At some depth
$h+g\le j<h+g+2J$ there are cuts $u<v$ in the resulting closed
interval with $|H(v)-H(u)|\ge M+2$.

Let $\epsilon$ be the sign of $H(v)-H(u)$. Take the last visits in
$[u,v]$ to the heights $H(u)$ and $H(u)+\epsilon$. Both exist.
Each is at least $M+1$ steps before $v$, and neither height is
revisited through $v$. The cuts belong to the half-open interval
$I_j(q)$ and have opposite parities since $H(x)\equiv x\pmod2$.
This proves the theorem with $D(M)=g+2J$.
\end{proof}

Starting with any odd cut and choosing the odd descendant at each
stage proves the chain assertions, using thresholds $1,2,\ldots$
or a fixed threshold throughout. In particular for every $M$ there
are $q,p$ with $d(q),d(p)>M$ at some separation $j\le D(M)$.

\begin{corollary}\label{cor:progression}
Given any odd starting cut and an integer $M\ge1$, there is one
infinite chain of descendants with the following property.
For every $r\ge2$ it contains $r$ odd cuts whose depths form an
arithmetic progression and whose waits all exceed $M$.
\end{corollary}
\begin{proof}
Follow the chain for the fixed threshold $M$. Color each nonnegative
integer $n$ by the distance to the first selected depth strictly
greater than $n$. These colors lie in $\{1,\ldots,D(M)\}$.
By van der Waerden's theorem \cite{vdw} there is a monochromatic
progression of length $r$ and positive common difference. Translate
it by its common color. All the resulting depths are selected.
\end{proof}
The common difference may depend on $M$ and $r$. Indeed when $M\ge82$
it is at least five, by \eqref{eq:three} for separations one to three,
and by Theorem~\ref{th:alignment} for separation four, since every
selected cut is odd. Conjecture~\ref{con:four} asks for a fixed difference
of four for two cuts, with no restriction on their parities.

\section{Two generations over other alphabets}\label{sec:two}

\begin{theorem}\label{th:b}
Let $b\ge2$ and let $x$ be a smooth row over $\{1,b\}$.
\begin{enumerate}
\item For even $b$ the sharp upper bound for $\min(d(p),e_2(p))$ is
\[
           C_b=\begin{cases}
                    10,& b=2,\\
                    b^3+b^2+b,& b\ge4.
                 \end{cases}
\]
It is attained in $K_b$. For even $b\ge4$ equality holds exactly
when the word at the second ancestor begins with
$1^b(b1)^{b/2}b^b$, the first expansion starts with $b$, and the
cut is at the left end of the first tile.
\item For odd $b\ge3$ there are infinitely many cuts in $K_b$ with
$d(p)=e_2(p)=\infty$. The same holds with 2 replaced by any positive
even separation.
\end{enumerate}
\end{theorem}

The even case extends \cite[Proposition 5]{three} for $b=8$.
The odd case extends the $b=3$ construction in
\cite[Proposition 4]{three}. For the odd case see also the
substitution in \cite[equation (1)]{sing} and the identity at
twofold expansion boundaries in \cite[p.~141]{ha17}. We use a
single signed walk in the
bottom row for both parts.

\begin{proof}
Write $a=1$ and $B=b$ when denoting letters. Write $t=t_1t_2\ldots$
for the top word from the second ancestor. Letter $t_i$ gives $t_i$
copies of $c_i$ in the middle row, where $c_i$ alternates between
$1$ and $b$. In the bottom row its tile comprises $t_i$ alternating
runs of length $c_i$ each. Orient the signed height so that the first
run has positive sign. The cut is somewhere in the first tile, its
left endpoint included and its right endpoint excluded.

\smallskip\noindent
\emph{Upper bound for even $b$.}
Only a tile with $t_i=a$ changes the starting sign of the next
tile. A $B$ tile has zero net change in height. It suffices to find,
within $C_b$ letters of the beginning of tile 1, either the end of
the image of any balanced top prefix or a later visit to the height
at the cut.

If $t_1\ne t_2$, the first two letters balance and cost at most
$2b^2$. If $t$ begins with $BB$, the first two tiles each start
upward and end at height zero. The height at the cut lies in
$[0,c_1]$. Zero is revisited at the end of tile 1, and the first
run of tile 3 visits every positive height up to $c_1$. This costs
at most $b(c_1+c_2)+c_1\le b^2+2b$.

There remains an initial $a^m$ with $2\le m\le b$ copies left in
its run. That run has full length $b$. We distinguish three cases.

\begin{enumerate}
\item If the next run has length $b$, use the balanced prefix
$a^mB^m$. Its two groups have total cost at most $mb(b+1)$ by
bounding each $c_i$ by $b$. When $b=2$ we have $m=2$, and
alternation gives the sharper cost $(1+b)^2=9$.
\item If a singleton $B$ is followed by $a^b$, use the prefix
$a^mBa^m$. The middle $B$ tile has net zero. The last $m$ runs
retrace the first $m$ runs in reverse order with signs reversed.
Indeed their lengths are symmetric about position $m+1$, and
the first sign after the $B$ tile is opposite to the sign of the
last $a$ tile before it. Thus the initial height of the cut is
revisited. The $c_i$ alternate between $1$ and $b$, so any $m\le b$
successive ones have sum at most $b(b+1)/2$. The two outer groups
cost at most $b(b+1)$ and the middle tile at most $b^2$, in total
at most $(2b+1)b$.
\item Otherwise $B$ and the next $a$ are both singletons.
In the run lengths of the top row the preceding entry is $b$.
The run of 1s that follows it has length at least two, hence
exactly $b$. As $b$ is even, the next long run has letter $B$.
We have the balanced top prefix
\begin{equation}\label{eq:extreme}
                a^m(Ba)^{b/2}B^m .
\end{equation}
On any segment of at most $b$ successive indices the sum of the
$c_i$ is at most $b(b+1)/2$, strictly less for fewer than $b$.
Thus the two outer groups together cost at most $b(b+1)^2/2$.
Each middle pair costs at most $b^2+1$, with equality only if its
first $c_i$ is $b$. The sum is at most
\[
            \frac{b(b+1)^2+b(b^2+1)}2=b^3+b^2+b .
\]
For $b\ge4$ this is the only case that can reach $C_b$, and
equality requires $m=b$, $c_1=b$ and offset zero.

For $b=2$ in \eqref{eq:extreme} we have $t[1:6]=112122$.
If $c_1=1$ the first two bottom letters balance. If $c_1=2$
the initial ten signs are
$\mathtt{++-++--+--}$. Their first return is at ten, and a cut
one site later has wait two. This completes the upper bound.
\end{enumerate}

\smallskip\noindent
\emph{Equality.}
Let $b\ge4$ be even and impose the three stated conditions.
In \eqref{eq:extreme} with $m=b$ the first top return is at $3b$.
The initial surplus of $a$ is $b$ before the middle pairs and never
falls below $b-1$ within them. The terminal $B^b$ uses up the surplus
exactly. The cost calculation above is exact, so $e_2(p)=C_b$.

The first $b$ bottom runs have signed totals $(+b,-1)$ repeated
$b/2$ times. They stay strictly positive after the start and end at
$L=b(b-1)/2>b$. Each later $B$ tile has zero net change and dips
at most $b$ from its starting height. The intervening $a$ tiles
are single runs of length 1 with signs $+,-,+,-,\ldots$.
Thus all those $B$ tiles start at height at least $L$ and the
walk stays positive through $C_b$. This proves $d(p)>C_b$.

To see the pattern in $K_b$, start with its prefix $aB^b$.
Reading these letters as lengths gives the first $b+1$ runs
$a(B^ba^b)^{b/2}$. The next run starts with $B$, so even at
$b=2$ we can read the prefix $aB^ba^bB$. Expanding this longer
prefix gives
\[
              a(B^ba^b)^{b/2}(Ba)^{b/2}B^b .
\]
The cut $q=b^2-b+1$ just before the last $a^b$ in the first
parenthesis is odd. Hence $c_1=b$ and the cut $p=P_b^2(q)$,
where $P_b$ is the prefix sum of $K_b$, gives equality. For $b=2$
this prescription gives $q=3$ and $p=7$ as in the introduction.

\smallskip\noindent
\emph{Odd $b$.}
All letters now have odd length. At any odd top cut $r$ of $K_b$
the first middle letter is $b$, so the bottom tiles alternate
between an odd number of runs of length $b$ and an odd number of
runs of length 1. Choose the beginning of the last run of tile 1,
the cut
\[
         f(r)=P_b^2(r)+b\big((K_b)_{r+1}-1\big).
\]
The last run has the same sign as the first and contributes $+b$.
Every subsequent even-indexed tile starts down, dips by at most one
and contributes $-1$. Every subsequent odd-indexed tile starts up,
never dips below its starting height and contributes $+b$.
Thus $d(f(r))=\infty$. Moreover $f(r)$ is odd since $P_b$ preserves
parity. It exceeds $r$ because $P_b(r)>r$ for $r\ge2$ and the added
term is positive for $r=1$. The chain $r_0=1$, $r_{i+1}=f(r_i)$
therefore has infinite waits at every $r_i$ for $i\ge1$, with
each $r_i$ the second ancestor of $r_{i+1}$.
\end{proof}

\section{Finite witnesses and verification}\label{sec:checks}

\subsection{Classical sequence}
Table~\ref{tab:K} gives complete first returns. In the last row the
first tile is $[849\,250\,752,849\,250\,757)$ and the expanded
endpoint is $1\,053\,991\,832$. In particular
\[
                      B_4(K)\ \ge\ 204\,741\,077 .
\]
We claim only a lower bound. A finite prefix need not resolve both
waits for every cut near its end.

\begin{table}[ht]
\centering
\caption{Fourth-generation witnesses in $K$. All indices are cuts.
The first example is from \cite[\S4]{three}.}
\label{tab:K}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$q$ & $p$ & $d(q)$ & $d(p)$ & $e_4(p)$\\
\midrule
277\,880 & 1\,406\,689 & 26\,188 & 76\,262 & 132\,582\\
2\,146\,086 & 10\,864\,486 & 344\,490 & 3\,078\,822 & 1\,743\,992\\
43\,243\,526 & 218\,917\,138 & 6\,045\,592 & 27\,160\,050 & 30\,605\,260\\
167\,755\,536 & 849\,250\,755 & 40\,442\,682 & 951\,001\,112 & 204\,741\,077\\
\bottomrule
\end{tabular}
\end{table}

For discovery, \col{scan.cpp} generates $P^4(Q)$ letters, with
$Q=2\,500\,000\,000$ and $P^4(Q)=12\,656\,231\,189$.
Sweep the ancestor cuts backwards from $Q$ and the bottom cuts
backwards from $P^4(Q)$. A table indexed by relative height holds
the nearest cut strictly to the right with that height, if known.
On the upper row also store the image of that cut. The cuts to
process at $q$ are precisely those in $[P^4(q),P^4(q+1))$.
The sweep skips pairs with an unseen endpoint.

The shorter verification \col{witness.cpp} generates the sequence
in bytes, sums prefixes directly, verifies the ancestor inequalities
and reads forward until each first return. This checks all rows of
Table~\ref{tab:K} without reproducing the search. The same program
verifies the examples for 54, 254 and 894.

\subsection{Exhaustive bounds}
The program \col{tables.py} generates Tables~\ref{tab:cert}
and \ref{tab:continue} and lists the discarded extensions.
As a cross-check, \col{certify.py} uses all 78 top words of length
12 passing the run test and both choices of $c_4$. Of the $6\,318$
cases, 90 require continuation after the cutoff at 11 and the
condition $v_1=2$. It also recovers \eqref{eq:three} using top
lengths $10,14,28$ respectively. The independent
implementation \col{independent.cpp} starts from all $2^{12}$
top words, applies only three rounds of the necessary run test
and retains 80 words. It carries every known endpoint separately
through the expansion boundaries. It tests both last colors and
does not use the cutoff at 11. The resulting $6\,480$ initial
cases give the same bounds 54 and 894. For the hand proof over
even alphabets, \col{alphabets.py} checks the cases and the
fixed-point witnesses for $b=2,4,\ldots,34$.

\subsection{A larger example in a smooth row}\label{sec:smoothrecord}
This computer-assisted example supports Conjecture~\ref{con:all}
only. We do not know whether this word, or its alignment, occurs
in $K$. For the string
\[
        u=\mathtt{2212211222222111122112222121122212212211112222221}
\]
of length 49, put $s=(E_{u_1}\circ\cdots\circ E_{u_{49}})(12)$,
applying the rightmost expansion first. Let $z=\tail_3 E_1^4(s)$.
The seed $12$ is a prefix of $K$. Applying the same expansions to
$K$ gives one-sided smooth rows beginning with $s$ and $E_1^4(s)$,
respectively. We read $z$ from cut 3 of the latter.
The two indicated starting cuts, 0 above and 3 below, are related
since $s$ begins with 2 and $|E_1^4(2)|=5$.
\[
\begin{array}{c|r|r|r}
 \text{word}&\text{length}&\text{signed sum}&
             \text{minimum nonempty prefix sum}\\ \hline
 s\ \ (\card_2-\card_1)&1\,133\,349\,944&4\,224&1\\
 z\ \ (\card_1-\card_2)&5\,737\,587\,383&17\,235&1
\end{array}
\]
Neither wait ends in the observed letters. A return above must
include at least one more letter, whose image has positive length.
Thus in bottom units the score exceeds $5\,737\,587\,383$.

To verify the numbers, \col{smooth.cpp} summarizes a nonempty
piece by its length, sum and minimum nonempty prefix sum. Under
concatenation these triples combine by
\[
       (l,s,m)(l',s',m')=(l+l',s+s',\min(m,s+m')).
\]
After the inner expansions are formed, the starting letters for
the remaining expansions are the state. One input letter and this
state determine the two output pieces and the next state. A phase
flips exactly when its input piece has odd length. Cache these
calculations and remove the first three bottom letters only once.
The program gives the same answer with 14 and 15 outer expansions
of $s$ left to the cache, in each case followed by the last four.

\subsection{Reproduction}
Run \col{./check.sh} in the program folder for the finite upper
bounds, small witnesses and alphabet checks, or
\col{./check.sh -{}-full} to include both large classical examples,
the smooth-row calculation and the checks in Section~\ref{sec:adaptive} and Appendix~\ref{sec:rules}. The optional \col{-{}-search} reruns
the long backwards scan as well. The programs, their expected output
and the certificates are in the folder
\href{https://github.com/paglijoh-code/kolakoski-results/tree/main/results/structure/fourth-generation}{\texttt{fourth-generation}}
of the author's public repository
\texttt{kolakoski-results}.

\subsection{A finite test at each depth}\label{sec:test}
A cut may start at the second letter of a run. To keep track of this
possibility, use a colour $u_j\in\al$ and a mark $i_j\in\{0,1\}$ at
each level. We list them from the outside in, so the innermost
expansion is applied first. Write $(C'_k)$ for the following assertion.
There exist $k$ such pairs and finite words $A,B$ on $\al$, $B\ne
\varnothing$, such that
\[
 t_k=ABBB\cdots,\qquad
 t_{j-1}=\tail_{i_j} E_{u_j}(t_j)\quad (j=k,\ldots,1).
\]
Here $i_j=1$ is allowed only when $t_j$ begins with 2.
The word $t=t_0$ must satisfy \eqref{eq:positive} and
\eqref{eq:negative}, with $v=E_1^4(t)$. We say the string of
pairs \emph{survives} if it admits such $A,B$.

\medskip\noindent
\textbf{Depth criterion.}
\emph{Conjecture~\ref{con:all} holds if and only if $(C'_k)$
holds for every positive integer $k$. Each individual test is
decidable.}

\begin{proof}
First fix $k$ and allow an arbitrary infinite input $t_k$.
Every smooth ray admits such a representation. Indeed, realize
its first $N$ letters in a smooth row. Follow the cut up $k$
levels, recording the colour of the containing run and the number
of its letters before the cut, either zero or one. Read the top
row starting at the ancestor. As $N$ increases, pass to a subsequence
with all $k$ pairs fixed and the top rows converging prefix by prefix.
Expansions preserve prefixes, and the initial deletions are fixed.
The limit therefore produces the given ray.

Now suppose both inequalities hold for an infinite input. Read it
one letter at a time. After the first letter all deletions have
been made, since each operation leaves at least one letter.
At any subsequent input boundary let $x,y$ be the finite outputs
so far in $t$ and $v$. Once $|y|\ge4$, record the next run colours
in all $k+4$ expansions and the two nonnegative integers
\[
                        h(x)-1,\qquad -h(y).
\]
Infinitely many boundaries have the same colours. By Dickson's
lemma two of these, in order, have both integers nondecreasing.
For two coordinates this follows by taking an infinite nondecreasing
subsequence in the first coordinate and then a nondecreasing pair in
the second. Such a subsequence exists since a value either repeats
infinitely or one can keep picking larger values.

Take $A$ before the first boundary and $B$ between the two.
The same run colours reproduce both output pieces on reading $B$
again. During the repetition each intermediate height in the two
signed walks is at least the corresponding one during the previous
copy. Thus $AB^\infty$ works. This proves necessity by the smooth
version of Proposition~\ref{prop:marker}.

Conversely, take witnesses for increasing $k$ and a subsequence
of their outputs $t$ converging prefix by prefix. Both inequalities
hold in the limit. A finite factor in the output of a marked step
passes one round of the run test in Theorem~\ref{th:alignment}:
the retained lengths give a factor of the preceding word.
In particular, the remnant of a deleted initial double run is a
singleton and is discarded if it is at the edge. A nonempty test
word shortens at every such round. Thus every length-$n$ prefix
of the limit passes the entire test by using a witness with $k\ge n$
and that prefix.

For completeness, a word passing the test occurs arbitrarily far
from the left end in some smooth row. Induct on its length, with
any prescribed left margin. If its trimmed derivative is empty,
it is a single letter or two unequal letters, realized at a distant
run boundary by expanding $K$ with a suitable colour. Otherwise
realize the trimmed derivative with one extra letter of margin.
Expand the row, choosing the phase so the first retained run has
the required colour. A discarded singleton at either end is supplied
by one letter from the adjacent run. This proves the induction and
shows that the limit is a smooth ray. The smooth version of
Proposition~\ref{prop:marker} gives Conjecture~\ref{con:all}.

Finally, for fixed pairs, grow the binary tree of input prefixes,
rejecting illegal marks and violations already visible in either
output. If no infinite input works, some finite level is empty by
finite branching. If one works, the two boundaries just proved to
exist appear in a finite branch. Breadth-first search can check both
stopping conditions. There are finitely many choices of pairs.
\end{proof}

Omitting the marks imposes an extra boundary condition. For instance
at the ancestor $q=167\,755\,536$ in Table~\ref{tab:K} the word
starts $22|1|22|1|2|11|22$. Counting from this cut as if all initial
runs were complete gives successive beginnings $212112$ and $111$.
The latter cannot have run lengths in $\al$. Thus even a very large
score need not give three levels of complete initial runs. A single
failed depth of the \emph{marked} test would disprove both
conjectures.

\subsection{Evidence for the depth criterion}\label{sec:cert}
The following counts are computer-assisted. They count the strings of
$k$ pairs, legal marks included, that survive in the sense of
Section~\ref{sec:test}.
\[
\begin{array}{c|rrrrrrr}
 k&1&2&3&4&5&6&7\\ \hline
 \text{strings}&1&2&3&5&7&12&19\\[2pt]
 k&8&9&10&11&12&13&14\\ \hline
 \text{strings}&33&75&152&257&426&741&1292
\end{array}
\]
For example, the ratios at the last three steps are approximately
$1.66,1.74,1.74$. This is a finite observation. We also verify
$(C'_k)$ for every $k\le26$ by exhibiting witnesses with all marks
zero. These tests support Conjecture~\ref{con:all} only.

Start with the empty string. Extend every survivor by all four
possible pairs at its inner end. A deleted parent cannot have a
surviving child, since applying the innermost operation to an
ultimately periodic word preserves ultimate periodicity. Indeed
one or two periods restore the alternating colour. For each
survivor we supply $A,B$ and check the two walks on the expansion
of $AB$. The input contributed by $B$ has even length at every
expansion, so all colours recur. We check the two signed gains are
nonnegative. For each other child we exhaust all legal input
prefixes until every branch fails. Among the rejected children the
longest legal input has length 12. The file \col{boundary.cpp}
checks 3,025 positive certificates and 3,911 exclusions for the
table. It also checks the separate calculation through depth 26.

\subsection{Continuing the string of pairs}\label{sec:continue}
Digits $1,2$ give the two colours without a mark and $3,4$ the
same colours with a mark. A mark requires the next colour to be 2.
For a legal string $a$ start with $w=2$ if its last pair is marked
and with the empty word otherwise. Work from the inside out, putting
\[
                 w\longleftarrow\tail_{i_j}E_{u_j}(w1).
\]
Call the result $F(a)$. The appended 1 supplies the first letter
of the next run, whatever its length. Thus every legal input gives
this prefix. Indeed the two possible next lengths 1 and 2 give
exactly one more common letter, then different letters. This
proves maximality by induction, since the initial deletion, if
any, preserves the first disagreement.

These prefixes are nested under extension. Each replacement adds
$1+\card_2(w)-i_j\ge1$ letters. Hence an infinite string works
exactly when all its forced prefixes and their fourfold images
pass \eqref{eq:positive} and \eqref{eq:negative}. The limit is smooth
by the trimmed derivative argument of Section~\ref{sec:test}.
Passing this prefix test at one depth alone need not give survival.

For the string
\[
   s=\mathtt{2212211222\,2221111221\,2444221344\,2114212323\,2424242122\,2211121444\,23},
\]
the first 46 pairs survive by a computer-assisted check in
Appendix~\ref{sec:rules}. The same appendix excludes short
periodic tails with short initial segments, and gives two parents with identical
visible walks but different required next pairs.

\subsection{Choosing two pairs at a time}\label{sec:adaptive}
A choice at each step can use the information in both walks. For a
string $a$ passing the prefix test, put
\[
              X(a)=h(F(a)),\qquad Y(a)=1-h(E_1^4(F(a))).
\]
Among the two-pair extensions passing the test choose the one with
largest $XY$, taking the first in digit order in case of a tie.
This is a search rule, with no guarantee that the choice survives.

\medskip\noindent
\textbf{A smooth-row score (computer-assisted).}
Starting with the first 20 digits of $s$ in Section~\ref{sec:continue},
this rule produced $s$ and then the six digits $232214$. Put
$a=s\,232214$, $x=F(a)$ and $y=\tail_3 E_1^4(x)$. The direct check
in \col{measure.cpp} gives
\[
\begin{array}{c|r|r|r}
 &\text{length}&\text{signed gain}&\text{least nonempty prefix gain}\\ \hline
 x\ (h) &2\,317\,828\,684\,266&268\,878&1\\
 y\ (-h)&11\,734\,008\,313\,649&261\,081&1
\end{array}
\]
The program expands the inner 48 levels literally. It tabulates
the remaining 20 unmarked expansions and the four lower ones,
supplying the provisional length 1 at each of the 20 levels.
It reads the first tile separately to remove the first three sites
of the lower walk.

To realize $x$ in a smooth row, start in $K$ at a 2 and build the
tower outwards. At each step choose the phase of the whole row so
that the run at the current cut has the specified colour, and put
the next cut at its start or one letter inside according to the mark.
The next colour condition makes every such deletion legal. The
suffix at the resulting cut $q$ starts with $x$. Expand the whole
row four more times, each time arranging colour 1 at the corresponding
cut. Take the bottom cut three letters into the image of the first 2,
which has length 5. Its fourth ancestor is $q$. The bottom wait
exceeds $|y|$ and the top wait exceeds $|x|$, so its expanded return
ends strictly beyond $y$ as well. This proves a score above
$11\,734\,008\,313\,649$ for smooth rows. The calculation establishes
neither the occurrence in $K$ nor survival at depth 68.

\section{Why we believe it, and where proofs stop}

The first three separations give $4,10,82$. At the fourth the
largest values found in $K$ in longer and longer searches were
\[
 76\,262,\qquad 1\,743\,992,\qquad 27\,160\,050,\qquad 204\,741\,077.
\]
What suggests Conjecture~\ref{con:four} is only that the largest
known score keeps growing with the length searched. The common offset
and phases add nothing, since Theorem~\ref{th:alignment} forces them
above 54. The longer smooth examples and the marked tests support
Conjecture~\ref{con:all} alone. No finite list proves unboundedness.

We tried to force a contradiction at finite depth, as for the
first three separations. The marked test still has a witness at
depth 46. Its constant input tail contains triples, so it cannot
itself be the image of another row. We tried repeating colours
from the start without marks. At depth seven the sole survivor
is $2212211$. Positions $2,3$ exclude period 1, $1,3$ exclude
period 2, $4,7$ exclude period 3 and $2,6$ exclude period 4.
Appendix~\ref{sec:rules} rules out short periods even with marks.
Choosing large end heights led to Section~\ref{sec:adaptive},
but the winning block can leave no legal input of length five.
At depths 48 and 50 we also tried cycles returning all phases
with zero net change in both heights. In each of the two examples
recorded with the certificates the lower walk crossed its bound
within the cycle. These failures concern individual inputs only.
We lack a condition that guarantees another surviving block
and is preserved by the choice. A construction yielding a morphic
smooth sequence would also have to confront
\cite[Conjecture 1.21(viii)]{ch2}.

For $K$ the alignment must also occur there, as in
\eqref{eq:marker}. Theorem~\ref{th:return} lets the separation vary.
Theorem~\ref{th:chain} rules out keeping four waits long on a chain
with spacing four. Neither decides the question for two cuts at
that fixed separation.

\appendix
\section{Certificates and continuation rules}\label{sec:rules}
\subsection{The depth-46 certificate}
Use the string $s$ in Section~\ref{sec:continue}.
Let $A$ be the first 402 letters of $F(s_{47}\cdots s_{62})$
followed by $111121212121$, and take $B=1^{512}$. Only the
first 46 pairs enter the marked tower. The program \col{branch.cpp}
checks every mark and verifies that the same phases follow $A$ and
$AB$. Writing the two gains as $h$ on the upper word and $-h$ on
its fourfold image, it gives
\[
\begin{array}{l|rrr}
 &\text{gain over } A&\text{gain over }B&
       \text{least prefix gain within }B\\ \hline
 t&42\,537&60\,108&-1\,918\\
 v&99\,252&0&-28\,181
\end{array}
\]
On $A$ the least nonempty prefix gain is 1 both above and below,
where for this minimum alone we start the lower walk after site 3.
The gains on $A$ absorb both deficits on $B$. The lower walk loses
no ground over a whole period, and the upper walk gains.
Thus $AB^\infty$ works at depth 46. All shallower depths follow by
absorbing inner operations into the ultimately periodic input.

\subsection{Computer-assisted exclusions}
No infinite string of pairs with preperiod plus period at most 20
works. The prefix test leaves $96\,915$ strings at depth 20.
For each such string and each $1\le p\le20$, repeat its final
$p$ pairs, discarding illegal joins. This covers every proposed
periodic tail with preperiod at most $20-p$. All $1\,685\,800$
tests fail by depth 56. The last failure, in the lower walk, has
initial segment $221$ and repeating block $24223232221223244$.
The program \col{rule.cpp} implements the replacement incrementally.
If a provisional last run of colour $b$ acquires length $a$, append
$b^{a-1}(3-b)$, with the last letter now provisional. This increment
passes through the remaining levels. The program stores the two
height changes and prefix minima as in Section~\ref{sec:smoothrecord}.

This also rules out small machines that append a fixed number $p$
of pairs at a time. Suppose that after $d$ prescribed pairs each
of $N$ states determines the next block and the next state.
Among the first $N+1$ states two agree. From the earlier visit
onwards the output repeats, with preperiod plus period at most
$d+pN$. Thus $d+pN\le20$ is impossible. For instance, if the first
two pairs are given and each further pair depends only on the
preceding two, then $d=2$, $p=1$ and there are at most 12 legal
two-pair states. This argument puts no bound on a rule with
access to unbounded height data.

We also tested all 75 surviving strings with no marks at depths
20 through 26. After each one we allowed a repeating block of
$p$ pairs, now \emph{with} marks. For $p=1,\ldots,6$ respectively
the last failures came at depths $38,42,44,48,50,51$. Thus none
of these starts admits any such periodic continuation.

\subsection{Choices at depth 20}
Even one step depends on information well beyond the last few
pairs. In the following table every parent survives. The right
column lists \emph{all} single pairs that preserve survival.
\[
\begin{array}{cc}
\text{parent at depth 20}&\text{possible pair at depth 21}\\ \hline
22122112222142124242&\varnothing\\
2212422\mathbf{1}442132211211&1\\
2212422\mathbf{3}442132211211&2\\
22124\,242222213242142&2\\
24232\,242222213242142&1\\
221221122222211342\,32&1\\
221221122222211342\,11&2
\end{array}
\]
The second and third rows differ only in the eighth mark. Rows four
and five agree on their final 15 pairs. Thus even on parents admitting a
child no rule using only those 15 pairs can work for \emph{every}
such parent. In the last two rows even the two observed walks
coincide. Indeed $F(32)=F(11)=12$, so the common outer string gives
the same $4\,642$ letters above and $23\,555$ below. The required
next pairs are different. The check of Section~\ref{sec:cert}
verifies thirteen loops and exhausts the other twenty-two children.
These obstructions still allow a rule on a specially chosen branch.

\subsection{Failure of the two-pair rule}
For $a=221221122222211111212122$ the winning block is $24$,
with margins $(37,41)$. Its product $1\,517$ exceeds the next
largest, $1\,184$. But the input tree for $a\,24$ has just eleven
legal nonempty nodes, none past length four. Both $a\,21$ and
$a\,22$ survive by the certificates of Section~\ref{sec:cert}.
Thus even a strict best choice can lose the possibility of
continuation. The calculation is included in \col{boundary.cpp}.

\section*{Authorship and verification}
\emph{Use of AI.} The results were discovered with AI research tools
directed by the author. The text of this paper was written mainly
by AI tools.

Two AI referees checked the proofs, the second without having seen
the first report. The changes they asked for were made.

\emph{Reading.} The author has read the abstract and the introduction,
and relies on the Lean proof described below, on the programs and on
checks by AI referees for the rest.

No person has checked the proofs line by line. There has been no peer
review by a journal.

\emph{Formal proof.} The package
\href{https://github.com/paglijoh-code/fourth-generation-palomar}{\texttt{fourth-generation-palomar}}
contains Lean~4 proofs, also written with AI tools, of every numbered
theorem, proposition, lemma and corollary of this paper, of the smooth
version of Proposition~\ref{prop:marker} and of the depth criterion in
Section~\ref{sec:test}. One part is missing. That the bounds 254 and 894
of Theorem~\ref{th:chain} are attained in $K$ rests on the programs of
Section~\ref{sec:checks}, as do the large examples. The package states the
two conjectures as open and does not assume them. It has been built in
full on a clean machine, and its proofs use only Lean's three standard axioms
(\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}).

\end{document}